\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\providecommand{\ul}[1]{\underline{#1}}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\ifLuaTeX
  \usepackage{luacolor}
  \usepackage[soul]{lua-ul}
\else
\fi
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\begin{document}


\textbf{P versus NP: finite semantic closure}

\textbf{PROBLEM NO PROBLEM}

\emph{Current-State Existential Folding and Verified Semantic Closure}

\textbf{Virgil Lee Gattenby}

18 September 2026

\begin{quote}
\emph{\textbf{``We must know, we shall know.''}}\\
--- David Hilbert {[}13{]}, translated from German
\end{quote}

\section{\texorpdfstring{\textbf{Abstract}}{Abstract}}\label{abstract}

I start with the Boolean state in hand. Choose one variable and ask what
remains when it is 0 and when it is 1. Join those two restrictions with
existential OR, then use that result as the next current state. Repeat
until no assignment coordinates remain. I want to know whether every
step preserves the truth needed to answer SAT, and what work the machine
must do to carry that truth forward.

The construction follows ten stages, M0--M9: Type-Set Zero, Distinction,
Current number, VPA rotation, Hinge siblings, Mirror closure,
Existential fold, Current successor, Ordinal succession, and Local
closure. Mirror closure records shared truth and unmatched residue; the
fold eliminates the selected coordinate. Each successor, rather than the
original formula, supplies the next step.

Lean verifies the Boolean fold identity, its one-step existential
meaning, and repeated semantic elimination for every finite variable
count. A separate benchmark checks 17,902 normalized three-variable CNFs
through 53,706 folds. An independently implemented Boolean-mask checker
agrees at the initial, intermediate, and terminal states. Replacing OR
with AND triggers the negative control.

This establishes finite semantic Local Closure, not a conventional proof
that P = NP. The present truth-table implementation starts with 2\ensuremath{^{n}}
entries. A polynomial-time result still needs a compact exact
representation and polynomial bounds for every operation across the full
succession. Counting the folds does not pay for what is inside them.

\textbf{Claim boundary: finite semantic correctness CLOSED; finite
replay VERIFIED; standard-machine polynomial time and conventional P =
NP NOT ESTABLISHED.}

\section{\texorpdfstring{\textbf{Contents}}{Contents}}\label{contents}

1. The question and the exact claim

2. Boolean algebra, CNF encoding, and the current-state fold

3. Current-state construction

4. Lemmas and the local closure theorem

5. Machine-checked semantic core

6. Finite implementation, independent checker, and receipts

7. Complexity: where the proof stops

8. Source authority and reproducibility

9. Methodological note

10. Conclusion

References

\section{\texorpdfstring{\textbf{1. The question and the exact
claim}}{1. The question and the exact claim}}\label{the-question-and-the-exact-claim}

Boolean satisfiability asks whether a Boolean formula has at least one
satisfying assignment. Cook, Levin, and Karp placed SAT and related
problems at the center of the modern P-versus-NP landscape {[}1--3{]}.
In the conventional formulation, P contains decision problems solvable
in deterministic polynomial time, while NP contains decision problems
whose proposed solutions can be verified in polynomial time {[}4--6{]}.
Because SAT is NP-complete, a deterministic polynomial-time SAT
algorithm would imply P = NP.

I keep correctness and cost separate. An algorithm can return the right
answer every time and still carry an exponential amount of work. The
first obligation is to show that the fold preserves existential truth.
The second is to account for the size of the state and the work needed
to update it.

\textbf{SEMANTIC QUESTION}

If one Boolean coordinate is eliminated at a time from the current
state, does the successor retain exactly the original
state\textquotesingle s existential truth over the eliminated
coordinates?

\textbf{COMPLEXITY QUESTION}

Can that current state be represented and updated on a standard
deterministic machine with total cost bounded by a polynomial in the
length of the original input?

The first question is answered here. The second remains open. I keep
them separate because a correct answer does not tell me what it cost to
obtain it. Both questions deserve an answer; proving one does not
dispose of the other.

The original state appears once, at bootstrap. Every later step operates
on the successor produced by the preceding step.

\includegraphics[page=1,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{PNP_Figures.pdf}

Figure 1. Exact existential folding of Boolean assignment space. The
three-variable assignment cube is reduced by successive existential
folds from 2\ensuremath{^{3}} states to the terminal SAT/UNSAT value.

\section{\texorpdfstring{\textbf{2. Boolean algebra, CNF encoding, and
the current-state
fold}}{2. Boolean algebra, CNF encoding, and the current-state fold}}\label{boolean-algebra-cnf-encoding-and-the-current-state-fold}

I first encode the CNF as a Boolean-valued expression, then define the
restrictions, the fold, and the shared-truth accounting that connects
them.

\subsection{\texorpdfstring{\textbf{2.1 Boolean quotient
algebra}}{2.1 Boolean quotient algebra}}\label{boolean-quotient-algebra}

For a finite CNF F on variables \ensuremath{x_{1}},\ldots,\ensuremath{x_{n}}, the governing source uses
the Boolean quotient algebra

\begin{quote}
\ensuremath{\mathbb{B}_n} = \ensuremath{\mathbb{Z}}{[}\ensuremath{x_{1}},\ldots,\ensuremath{x_{n}}{]} / \ensuremath{\langle}\ensuremath{x_{i}^{2}} - \ensuremath{x_{i}} : 1 \ensuremath{\le} i \ensuremath{\le} n\ensuremath{\rangle}.
\end{quote}

Literal, clause, and formula values are encoded by

L(\ensuremath{x_{i}})=\ensuremath{x_{i}}, L(\ensuremath{\neg}\ensuremath{x_{i}})=1-\ensuremath{x_{i}},

\ensuremath{C_{j}} = 1 - \ensuremath{\prod_{l\in C_j}} (1 - L(l)), \ensuremath{f_F} = \ensuremath{\prod_{j}} \ensuremath{C_{j}}.

On Boolean assignments these expressions evaluate to Boolean truth. The
existential interpretation below applies to Boolean-valued current
states. It is not licensed for arbitrary integer-valued elements merely
because the notation looks cooperative.

Shannon's switching algebra provides historical context for Boolean
relations {[}7{]}. Symbolic representations such as binary decision
diagrams show why a simple Boolean operation need not have a small
representation {[}8{]}. I do not claim novelty for the OR identity or
existential elimination. The contribution documented here is the
current-state construction and its checked semantic result.

\subsection{\texorpdfstring{\textbf{2.2 One selected
coordinate}}{2.2 One selected coordinate}}\label{one-selected-coordinate}

Fix the coordinate order \ensuremath{x_{1}},\ldots,\ensuremath{x_{n}}. At step i, where 0 \ensuremath{\le} i
\textless{} n, the current state \ensuremath{f_{i}} has already eliminated \ensuremath{x_{1}},\ldots,\ensuremath{x_{i}};
the next coordinate is \ensuremath{x_{i+1}}. Define its two restrictions

a = \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=0}}, b = \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=1}}.

The existential fold is

\begin{quote}
\ensuremath{\mathcal{E}_{x_{i+1}}}(\ensuremath{f_{i}}) = a \ensuremath{\lor} b = a + b - ab.
\end{quote}

For a,b\ensuremath{\in}\{0,1\}, the four cases are 0,1,1,1. Therefore a+b-ab is exactly
Boolean OR. Pointwise, for every assignment r to the coordinates that
remain,

\ensuremath{\mathcal{E}_{x_{i+1}}}(\ensuremath{f_{i}})(r)=1 \ensuremath{\Leftrightarrow} \ensuremath{\exists}c\ensuremath{\in}\{0,1\} such that \ensuremath{f_{i}}(c,r)=1.

One coordinate disappears. Its existential meaning does not.

\includegraphics[page=2,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{PNP_Figures.pdf}

Figure 2. One-step Boolean hinge. The sibling truth sheets f(0,a) and
f(1,a) are paired on the selected coordinate and resolved by h\_f(a) =
f(0,a) \ensuremath{\lor} f(1,a).

\subsection{\texorpdfstring{\textbf{2.3 Mirror receipt before
action}}{2.3 Mirror receipt before action}}\label{mirror-receipt-before-action}

M5 records the shared and unmatched parts before M6 performs existential
elimination. For Boolean a and b,

shared = ab, left residue = a(1-b), right residue = (1-a)b,

\begin{quote}
shared + left residue + right residue = a + b - ab = a \ensuremath{\lor} b.
\end{quote}

M5 is the provenance receipt. M6 is the existential action. The receipt
and the transaction are related; they are not the same line item.

\subsection{\texorpdfstring{\textbf{2.4 A complete fold, with the
remainder
visible}}{2.4 A complete fold, with the remainder visible}}\label{a-complete-fold-with-the-remainder-visible}

Consider F = (\ensuremath{x_{1}} \ensuremath{\lor} \ensuremath{x_{2}}) \ensuremath{\land} (\ensuremath{\neg}\ensuremath{x_{1}} \ensuremath{\lor} \ensuremath{x_{3}}). The two clauses ask different
things of \ensuremath{x_{1}}. Setting \ensuremath{x_{1}} to zero leaves \ensuremath{x_{2}}; setting it to one leaves \ensuremath{x_{3}}.
Both restrictions belong to the same current formula. That shared origin
matters before any cancellation is discussed.

\ensuremath{f_{0}} = (\ensuremath{x_{1}} + \ensuremath{x_{2}} - \ensuremath{x_{1}}\ensuremath{x_{2}})(1 - \ensuremath{x_{1}} + \ensuremath{x_{1}}\ensuremath{x_{3}}).

a = \ensuremath{f_{0}}\ensuremath{\vert_{x_1=0}} = \ensuremath{x_{2}}, b = \ensuremath{f_{0}}\ensuremath{\vert_{x_1=1}} = \ensuremath{x_{3}}.

The shared truth is \ensuremath{x_{2}}\ensuremath{x_{3}}. The left residue is \ensuremath{x_{2}}(1-\ensuremath{x_{3}}), and the right
residue is (1-\ensuremath{x_{2}})\ensuremath{x_{3}}. These three Boolean pieces are disjoint: where both
restrictions are true, the shared piece carries that truth once; where
only one is true, its residue survives. Nothing needs to disappear
merely to make the expression shorter.

\ensuremath{f_{1}} = \ensuremath{x_{2}}\ensuremath{x_{3}} + \ensuremath{x_{2}}(1-\ensuremath{x_{3}}) + (1-\ensuremath{x_{2}})\ensuremath{x_{3}}\\
= \ensuremath{x_{2}} + \ensuremath{x_{3}} - \ensuremath{x_{2}}\ensuremath{x_{3}}.

Now eliminate \ensuremath{x_{2}} from \ensuremath{f_{1}}, rather than returning to \ensuremath{f_{0}}. The restrictions
are \ensuremath{x_{3}} and 1. Their shared part is \ensuremath{x_{3}}; the left residue is zero and the
right residue is 1-\ensuremath{x_{3}}. The account still records both possibilities, but
existential truth has become constant.

\ensuremath{f_{2}} = \ensuremath{x_{3}} + 1 - \ensuremath{x_{3}} = 1, \ensuremath{f_{3}} = 1 + 1 - 1 = 1.

The fixed three-coordinate schedule therefore ends in SAT. The last fold
removes an assignment coordinate even though no variable remains in the
function's support. This is the distinction behind Lemma 3: support
sizes are 3, 2, 0, 0, while remaining coordinate counts are 3, 2, 1, 0.
A fold can finish its administrative work after the answer is already
constant.

For the opposite terminal, take G = \ensuremath{x_{1}} \ensuremath{\land} \ensuremath{\neg}\ensuremath{x_{1}}. Its encoding \ensuremath{x_{1}}(1-\ensuremath{x_{1}}) is
zero in the quotient algebra. Both restrictions are zero, their fold is
zero, and the result is UNSAT. For the negative control, take H = \ensuremath{x_{1}}:
its restrictions are 0 and 1. OR returns 1; replacing OR with AND
returns 0 and loses a satisfying assignment. The checker has something
definite to object to.

These calculations illustrate the algebraic restrictions and folds. They
do not supply an implementation of the separate mirror-certificate
protocol.

\section{\texorpdfstring{\textbf{3. Current-state
construction}}{3. Current-state construction}}\label{current-state-construction}

The ten stages below organize the current-state construction {[}16{]}.
They specify the order of operations. Section 4 gives the four
supporting lemmas and the local closure theorem; Section 5 identifies
the corresponding Lean statements. A stage label is not an additional
theorem.

Source authority. The locked MATHIC identified in Section 8 governs the
construction order, stage names, and declared scope. This manuscript
supplies a conventional exposition. Its notation conventions are
explicit below; they do not amend the locked artifact or extend its Lean
coverage.

Index convention. The source writes the selected coordinate as \ensuremath{x_{i}} in the
transition from \ensuremath{f_{i}} to \ensuremath{f_{i+1}}. Here \ensuremath{f_{0}} is the initial state and \ensuremath{x_{1}} is the
first coordinate, so the selected coordinate at state i is written \ensuremath{x_{i+1}}.
Only the coordinate label is shifted. The source's strict rank decrease
applies when that coordinate is present, as its accompanying explanation
specifies. The paper displays that condition explicitly and also records
non-increase for an absent coordinate.

Operational roles. Value \ensuremath{V_{i}} carries \ensuremath{f_{i}}. Perception \ensuremath{P_{i}} compares the two
restrictions of that same current state and records their shared and
unmatched truth. Action \ensuremath{A_{i}} commits the existential fold; the resulting
function becomes \ensuremath{V_{i+1}}. The rotation \ensuremath{\rho}\ensuremath{^{3}}=id concerns the three role
labels. It does not assert that three computations restore the original
formula.

A successor imprint \ensuremath{\sigma_{i+1}} denotes the committed successor record; \ensuremath{f_{i+1}} is
its Boolean mathematical payload. The ordinal label \ensuremath{\tau_{i}} records the
dependency order. Fold\ensuremath{_{0}} names the commitment of a completed fold, not an
additional Boolean operator. The \ensuremath{T_{9}}\ensuremath{\to}\ensuremath{T_{0}} notation records completion and
return to the next admission stage; it does not turn a UNSAT value of
zero into one.

The source requires a provenance certificate before antipodal
cancellation. Its local chart does not supply a complete executable
certificate format or verification predicate. The shared/residue
identity below therefore explains the Boolean accounting only. A
complete implementation of the certificate protocol remains outside the
formalized semantic core.

The construction follows the ten-stage sequence defined in {[}16{]}:

M0 \ensuremath{\to} M1 \ensuremath{\to} M2 \ensuremath{\to} M3 \ensuremath{\to} M4 \ensuremath{\to} M5 \ensuremath{\to} M6 \ensuremath{\to} M7 \ensuremath{\to} M8 \ensuremath{\to} M9 \ensuremath{\to} T0.

The strict role order is Value \ensuremath{\to} Perception \ensuremath{\to} Action \ensuremath{\to} emergent Value.
The successor is emergent from the completed action; it is not copied
from an earlier state.

\subsection{\texorpdfstring{\textbf{M0. Type-Set
Zero}}{M0. Type-Set Zero}}\label{m0.-type-set-zero}

\textbf{Type: base + law \ensuremath{\cdot} Atomic: reference \ensuremath{\cdot} Reflection: --- \ensuremath{\cdot} Fold:
--- \ensuremath{\cdot} Checksum: \ensuremath{\tau}-axis}

\ensuremath{\mathbb{B}_n} = \ensuremath{\mathbb{Z}}{[}\ensuremath{x_{1}},\ldots,\ensuremath{x_{n}}{]} / \ensuremath{\langle}\ensuremath{x_{i}^{2}} - \ensuremath{x_{i}}\ensuremath{\rangle}

Admits the governing base, Boolean type, lawful operators, ordinal
reference, and provenance before distinction.

\subsection{\texorpdfstring{\textbf{M1.
Distinction}}{M1. Distinction}}\label{m1.-distinction}

\textbf{Type: \ensuremath{\delta} \ensuremath{\cdot} Atomic: 0 \ensuremath{\leftrightarrow} 1 \ensuremath{\cdot} Reflection: armed \ensuremath{\cdot} Fold: --- \ensuremath{\cdot}
Checksum: typed}

\ensuremath{\delta} : 0 \ensuremath{\ne} 1, \{0,1\} \ensuremath{\subset} \ensuremath{\mathbb{B}_n}

Creates the first lawful Boolean difference. The distinction is typed
before VPA rotation begins.

\subsection{\texorpdfstring{\textbf{M2. Current
number}}{M2. Current number}}\label{m2.-current-number}

\textbf{Type: \ensuremath{\mathbb{B}_n} \ensuremath{\cdot} Atomic: \ensuremath{N_{i}} = \ensuremath{\langle}V,P,A\ensuremath{\rangle} \ensuremath{\cdot} Reflection: --- \ensuremath{\cdot} Fold: --- \ensuremath{\cdot}
Checksum: origin}

\ensuremath{N_{i}} = \ensuremath{\langle}\ensuremath{V_{i}}, \ensuremath{P_{i}}, \ensuremath{A_{i}}\ensuremath{\rangle}, \ensuremath{V_{i}} = \ensuremath{f_{i}}

Constitutes the exact formula-state being operated on now as one current
number.

\subsection{\texorpdfstring{\textbf{M3. VPA
rotation}}{M3. VPA rotation}}\label{m3.-vpa-rotation}

\textbf{Type: \ensuremath{\rho}\ensuremath{^{3}} = id \ensuremath{\cdot} Atomic: V \ensuremath{\to} P \ensuremath{\to} A \ensuremath{\cdot} Reflection: orientation \ensuremath{\cdot}
Fold: wait \ensuremath{\cdot} Checksum: VPA \ensuremath{\checkmark}}

\ensuremath{\rho}(V)=P, \ensuremath{\rho}(P)=A, \ensuremath{\rho}(A)=V, \ensuremath{\rho}\ensuremath{^{3}}=id

Performs the atomic Value-to-Perception-to-Action cycle.

\subsection{\texorpdfstring{\textbf{M4. Hinge
siblings}}{M4. Hinge siblings}}\label{m4.-hinge-siblings}

\textbf{Type: same \ensuremath{T_{0}} \ensuremath{\cdot} Atomic: \ensuremath{V_{i}^{0}} \ensuremath{\bowtie} \ensuremath{V_{i}^{1}} \ensuremath{\cdot} Reflection: reflect \ensuremath{\cdot} Fold:
wait \ensuremath{\cdot} Checksum: current \ensuremath{\checkmark}}

\ensuremath{V_{i}^{0}} = \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=0}}, \ensuremath{V_{i}^{1}} = \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=1}}

Reflects the exact current state into the two restrictions associated
with the selected Boolean coordinate.

\subsection{\texorpdfstring{\textbf{M5. Mirror
closure}}{M5. Mirror closure}}\label{m5.-mirror-closure}

\textbf{Type: provenance \ensuremath{\cdot} Atomic: shared once \ensuremath{\cdot} Reflection: cancel \ensuremath{\bot} \ensuremath{\cdot}
Fold: carry \ensuremath{\Delta} \ensuremath{\cdot} Checksum: mirror \ensuremath{\checkmark}}

S = ab, \ensuremath{\Delta_{0}} = a(1-b), \ensuremath{\Delta_{1}} = (1-a)b

Certifies mirror provenance, retains shared lawful truth once, and
preserves every unmatched residue. Only a certified antipodal component
may cancel. Desired-answer matching is not a certificate: failed pairing
returns HOLD or \ensuremath{\bot} (bottom), with no fabricated successor. The
decomposition above records Boolean truth; by itself it does not
establish a provenance certificate. M5 records and checks; M6 performs
existential elimination.

\subsection{\texorpdfstring{\textbf{M6. Existential
fold}}{M6. Existential fold}}\label{m6.-existential-fold}

\textbf{Type: x\ensuremath{^{2}} = x \ensuremath{\cdot} Atomic: a+b-ab \ensuremath{\cdot} Reflection: siblings joined \ensuremath{\cdot}
Fold: Fold\ensuremath{_{0}} \ensuremath{\cdot} Checksum: truth \ensuremath{\checkmark}}

\ensuremath{\mathcal{E}_{x_{i+1}}}(\ensuremath{f_{i}}) = \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=0}} + \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=1}} - \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=0}}
\ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=1}}

Applies exact Boolean existential OR and immediately folds the two
restrictions into one successor imprint.

\subsection{\texorpdfstring{\textbf{M7. Current
successor}}{M7. Current successor}}\label{m7.-current-successor}

\textbf{Type: normalize \ensuremath{\cdot} Atomic: \ensuremath{\sigma_{i+1}} \ensuremath{\cdot} Reflection: recorded \ensuremath{\cdot} Fold:
\ensuremath{\mu_{i+1}} \ensuremath{\le} \ensuremath{\mu_{i}} \ensuremath{\cdot} Checksum: rank \ensuremath{\checkmark}}

\ensuremath{f_{i+1}} = \ensuremath{\operatorname{Normalize}_{(x^2=x)}}(\ensuremath{\mathcal{E}_{x_{i+1}}}(\ensuremath{f_{i}})), \ensuremath{\mu_{i}} = \textbar Var(\ensuremath{f_{i}})\textbar{}

Normalizes the fold and binds it as the next exact current state. Here
Var(\ensuremath{f_{i}}) is the set of coordinates on which \ensuremath{f_{i}} depends. Support never
grows; if \ensuremath{x_{i+1}} belongs to Var(\ensuremath{f_{i}}), then \ensuremath{\mu_{i+1}} \ensuremath{\le} \ensuremath{\mu_{i}}-1. The remaining
assignment coordinates number n-i, even when some are absent from the
support.

\subsection{\texorpdfstring{\textbf{M8. Ordinal
succession}}{M8. Ordinal succession}}\label{m8.-ordinal-succession}

\textbf{Type: \ensuremath{\tau_{i}} \ensuremath{\to} \ensuremath{\tau_{i+1}} \ensuremath{\cdot} Atomic: next current \ensuremath{\cdot} Reflection: repeat
lawful \ensuremath{\cdot} Fold: \ensuremath{\le} n folds \ensuremath{\cdot} Checksum: continuity \ensuremath{\checkmark}}

\ensuremath{f_{k}} \ensuremath{\equiv} \ensuremath{\exists}\ensuremath{x_{1}}\ensuremath{\cdots}\ensuremath{\exists}\ensuremath{x_{k}} \ensuremath{f_{0}}, \ensuremath{f_{i+1}} is the only input to the next fold

Repeats the same atomic measure on the exact successor along the ordinal
axis; it never restarts from the immutable original formula.

\subsection{\texorpdfstring{\textbf{M9. Local
closure}}{M9. Local closure}}\label{m9.-local-closure}

\textbf{Type: \ensuremath{T_{9}} \ensuremath{\to} \ensuremath{T_{0}} \ensuremath{\cdot} Atomic: \ensuremath{f_{n}} \ensuremath{\in} \{0,1\} \ensuremath{\cdot} Reflection: provenance
kept \ensuremath{\cdot} Fold: terminal \ensuremath{\cdot} Checksum: PASS}

\ensuremath{f_{n}} = 1 \ensuremath{\Leftrightarrow} \ensuremath{\exists}\ensuremath{x_{1}}\ensuremath{\cdots}\ensuremath{\exists}\ensuremath{x_{n}} \ensuremath{f_{0}} = 1 \ensuremath{\Leftrightarrow} F is satisfiable

Returns the exact Boolean terminal after at most n coordinate
eliminations. The typed \ensuremath{T_{9}}-to-\ensuremath{T_{0}} return completes the local continuity
checksum.

\section{\texorpdfstring{\textbf{4. Lemmas and the local closure
theorem}}{4. Lemmas and the local closure theorem}}\label{lemmas-and-the-local-closure-theorem}

Let \ensuremath{F_{0}}=F and let \ensuremath{f_{0}}=f\_F be its encoding in the Boolean quotient
algebra. In the fixed coordinate order \ensuremath{x_{1}},\ldots,\ensuremath{x_{n}}, define for 0 \ensuremath{\le} i
\textless{} n

\ensuremath{f_{i+1}} = \ensuremath{\operatorname{Normalize}_{(x^2=x)}}(\ensuremath{\mathcal{E}_{x_{i+1}}}(\ensuremath{f_{i}})).

\subsection{\texorpdfstring{\textbf{Lemma 1. Exact existential
fold}}{Lemma 1. Exact existential fold}}\label{lemma-1.-exact-existential-fold}

For every assignment to the remaining coordinates,

\ensuremath{f_{i+1}}=1 \ensuremath{\Leftrightarrow} \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=0}}=1 \ensuremath{\lor} \ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=1}}=1 \ensuremath{\Leftrightarrow} \ensuremath{\exists}\ensuremath{x_{i+1}} \ensuremath{f_{i}}=1.

Proof. Substitute the two Boolean restrictions into a+b-ab and inspect
the four Boolean cases. The result is OR, so it is true exactly when at
least one restriction is true. \ensuremath{\blacksquare}

\subsection{\texorpdfstring{\textbf{Lemma 2. Continuity
invariant}}{Lemma 2. Continuity invariant}}\label{lemma-2.-continuity-invariant}

\ensuremath{f_{k}} \ensuremath{\equiv} \ensuremath{\exists}\ensuremath{x_{1}}\ensuremath{\cdots}\ensuremath{\exists}\ensuremath{x_{k}} \ensuremath{f_{0}}.

Proof. The k=0 case is immediate. Assume the statement for k. Lemma 1
gives \ensuremath{f_{k+1}}\ensuremath{\equiv}\ensuremath{\exists}\ensuremath{x_{k+1}} \ensuremath{f_{k}}. Substituting the induction hypothesis yields the
stated k+1 form. Each successor comes only from the exact current state.
\ensuremath{\blacksquare}

\subsection{\texorpdfstring{\textbf{Lemma 3. Atomic rank
descent}}{Lemma 3. Atomic rank descent}}\label{lemma-3.-atomic-rank-descent}

\ensuremath{\mu_{i}} = \textbar Var(\ensuremath{f_{i}})\textbar, \ensuremath{\mu_{i+1}} \ensuremath{\le} \ensuremath{\mu_{i}};\\
\ensuremath{x_{i+1}} \ensuremath{\in} Var(\ensuremath{f_{i}}) \ensuremath{\Rightarrow} \ensuremath{\mu_{i+1}} \ensuremath{\le} \ensuremath{\mu_{i}}-1.

Proof. Restriction removes \ensuremath{x_{i+1}} and introduces no new dependency. The
sum and product of the two restrictions depend only on remaining
coordinates; normalization using x\ensuremath{^{2}} = x preserves their function. Thus
support cannot grow, and it strictly decreases when the selected
coordinate was present. The assignment carrier loses one coordinate at
every fold, whether or not the function depended on it. After n folds no
assignment coordinate remains, so the result is scalar. Support size
bounds productive eliminations; n bounds all coordinate folds. Neither
bounds representation size or machine work. \ensuremath{\blacksquare}

\subsection{\texorpdfstring{\textbf{Lemma 4. Terminal
exactness}}{Lemma 4. Terminal exactness}}\label{lemma-4.-terminal-exactness}

\ensuremath{f_{n}}\ensuremath{\in}\{0,1\},

\ensuremath{f_{n}}=1 \ensuremath{\Leftrightarrow} \ensuremath{\exists}\ensuremath{x_{1}}\ensuremath{\cdots}\ensuremath{\exists}\ensuremath{x_{n}} f\_F=1 \ensuremath{\Leftrightarrow} F is satisfiable,

\ensuremath{f_{n}}=0 \ensuremath{\Leftrightarrow} F is unsatisfiable.

Proof. After every coordinate has been eliminated, no assignment
argument remains. The continuity invariant reduces the terminal to the
existential truth of the original Boolean formula. \ensuremath{\blacksquare}

\subsection{\texorpdfstring{\textbf{Theorem 1. Finite semantic local
closure}}{Theorem 1. Finite semantic local closure}}\label{theorem-1.-finite-semantic-local-closure}

For every natural number n, including n = 0, and every Boolean-valued
function f on \ensuremath{A_{n}} = Assignment(n), the recursively defined resolver
satisfies

\begin{quote}
resolve\ensuremath{_{n}}(f)=true \ensuremath{\Leftrightarrow} \ensuremath{\exists}a\ensuremath{\in}\ensuremath{A_{n}}, f(a)=true.
\end{quote}

Proof. Induct on n. At n = 0, Assignment(0) is Unit, with sole
assignment (). The resolver returns f(()), so its result is true exactly
when a satisfying assignment exists. For n + 1, every assignment is a
pair (b, a), where b is Boolean and a belongs to Assignment(n). The
hinge is true at a exactly when f(false, a) or f(true, a) is true. Apply
the induction hypothesis to this hinge function: the recursive result is
true exactly when some a and some b satisfy f(b, a). This proves the
equivalence for n + 1. \ensuremath{\blacksquare}

The construction is semantically exact on every declared finite Boolean
assignment carrier. This closes the semantic question stated in Section
1. It does not, by itself, close the standard-machine complexity
question.

\subsection{\texorpdfstring{\textbf{4.1 Formula
progression}}{4.1 Formula progression}}\label{formula-progression}

The argument follows the sequence below, from encoding the input to
interpreting the terminal value.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.2353}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.7647}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Encoding}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
L(\ensuremath{x_{j}})=\ensuremath{x_{j}}, L(\ensuremath{\neg}\ensuremath{x_{j}})=1-\ensuremath{x_{j}},\\
\ensuremath{C_{j}}=1-\ensuremath{\prod_{l\in C_j}}(1-L(l)), \ensuremath{f_{0}}=\ensuremath{\prod_{j}}\ensuremath{C_{j}}.\strut
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Restrictions \ensuremath{\cdot} M4} & \ensuremath{a_{i}}=\ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=0}},
\ensuremath{b_{i}}=\ensuremath{f_{i}}\ensuremath{\vert_{x_{i+1}=1}}. \\
\textbf{Accounting \ensuremath{\cdot} M5} & \begin{minipage}[t]{\linewidth}\raggedright
\ensuremath{S_{i}}=\ensuremath{a_{i}}\ensuremath{b_{i}},\\
\ensuremath{\Delta_{i}^{0}}=\ensuremath{a_{i}}(1-\ensuremath{b_{i}}), \ensuremath{\Delta_{i}^{1}}=(1-\ensuremath{a_{i}})\ensuremath{b_{i}}.\strut
\end{minipage} \\
\textbf{Successor \ensuremath{\cdot} M6--M8} &
\begin{minipage}[t]{\linewidth}\raggedright
\ensuremath{f_{i+1}}=Normalize(\ensuremath{S_{i}}+\ensuremath{\Delta_{i}^{0}}+\ensuremath{\Delta_{i}^{1}})\\
=Normalize(\ensuremath{a_{i}}+\ensuremath{b_{i}}-\ensuremath{a_{i}}\ensuremath{b_{i}}) \ensuremath{\equiv} \ensuremath{\exists}\ensuremath{x_{i+1}} \ensuremath{f_{i}},\strut
\end{minipage} \\
\textbf{Invariant} & \ensuremath{f_{k}} \ensuremath{\equiv} \ensuremath{\exists}\ensuremath{x_{1}}\ensuremath{\cdots}\ensuremath{\exists}\ensuremath{x_{k}} \ensuremath{f_{0}}. \\
\textbf{Terminal \ensuremath{\cdot} M9} & \begin{minipage}[t]{\linewidth}\raggedright
\ensuremath{f_{n}}=1 \ensuremath{\Leftrightarrow} F is satisfiable;\\
\ensuremath{f_{n}}=0 \ensuremath{\Leftrightarrow} F is unsatisfiable.\strut
\end{minipage} \\
\end{longtable}

Lemmas 1--4 establish the algebraic argument. Theorem 1 states the
recursive Boolean-function result represented in Lean. The finite replay
separately checks 17,902 formulas through 53,706 folds. Polynomial
machine cost remains the additional hypothesis of Proposition 2 in
Section 7.

\section{\texorpdfstring{\textbf{5. Machine-checked semantic
core}}{5. Machine-checked semantic core}}\label{machine-checked-semantic-core}

The Lean file verification/tryx-lean/TryxProof.lean deliberately
formalizes the semantic core without assuming a constant-cost
representation. It defines

Assignment(0)=Unit, Assignment(n+1)=Bool\ensuremath{\times}Assignment(n),

hinge(f,a)=f(false,a) OR f(true,a),

resolve(0,f)=f(()), resolve(n+1,f)=resolve(n,hinge(f)).

Lean proves three named PNP statements:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3863}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3790}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2347}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Lean theorem}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Checked statement}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Role in the paper}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
TRYX.PNP.boolean\_fold\_algebra & Integer encoding of a OR b equals
a+b-ab for Boolean a,b. & M6 algebra \\
TRYX.PNP.hinge\_exact & hinge(f,a)=true iff some Boolean branch makes f
true. & M4--M6 one-step semantics \\
TRYX.PNP.resolve\_correct & resolve(n,f)=true iff some assignment in
Assignment n makes f true. & M7--M9 repeated closure \\
\end{longtable}

The accepted proof commit is \path{496c55eb628588d1afbb49233ab8b91ddb82a271}.
Workflow run 34445813111 records acceptance by the Lean default kernel
and the independent nanoda checker. The theorem axiom reports contain
propext, as recorded by the repository evidence file.

The archived verification description also records comparison against
reference statements and permitted axioms, with reference placeholders
isolated from the solution. The repository pins the Lean toolchain and
package versions. These checks concern the named formal statements; they
do not certify every construction label or computational-cost claim in
the manuscript.

The Lean translation does not formalize the polynomial quotient
representation as an efficient data structure, the CNF encoder,
certified mirror-provenance packets, or a compact successor machine. A
proof should not receive credit for a theorem it never stated.
Mathematics does not grade on intention.

\subsection{\texorpdfstring{\textbf{5.1 What the formal statements
cover}}{5.1 What the formal statements cover}}\label{what-the-formal-statements-cover}

The three Lean statements have specific mathematical jobs.
boolean\_fold\_algebra covers the OR identity used at M6. hinge\_exact
connects the restrictions at M4 to existential truth at M6.
resolve\_correct covers repeated semantic elimination and its terminal
interpretation at M7--M9. Their correspondence is to these operations,
not to every label in the construction.

M0's integer quotient and CNF encoding are developed in Section 2; they
are not the data structures checked by these three Lean statements. M1's
Boolean distinction is represented by the Boolean carrier. M2 and M3
organize roles around the current state. M5 adds provenance obligations
beyond the shared/residue identity. The successor and terminal record
fields likewise require their own implementation checks.

The connection from the quotient calculation to the Lean carrier is
evaluation. Evaluate each polynomial on a Boolean assignment and
identify 0 and 1 with false and true. The relation x\ensuremath{^{2}}=x holds on those
assignments. Restriction commutes with evaluation, and a+b-ab evaluates
to Boolean OR. Inductively, an exact normalized polynomial fold and the
Boolean hinge therefore produce the same truth function. This paragraph
supplies the mathematical bridge; the cited Lean declarations do not
themselves formalize that polynomial evaluator.

The distinction permits a precise claim: the recorded Lean evidence
supports the named semantic statements. It does not certify an
unspecified certificate format, an efficient quotient implementation, or
the whole MATHIC merely by association.

\section{\texorpdfstring{\textbf{6. Finite implementation, independent
checker, and
receipts}}{6. Finite implementation, independent checker, and receipts}}\label{finite-implementation-independent-checker-and-receipts}

\begin{quote}
\emph{\textbf{``Beware of bugs in the above code; I have only proved it
correct, not tried it.''}}\\
--- Donald E. Knuth {[}14{]}
\end{quote}

\subsection{\texorpdfstring{\textbf{6.1 Enumerated
population}}{6.1 Enumerated population}}\label{enumerated-population}

The replay uses three Boolean variables. For each variable, a clause may
contain the positive literal, the negative literal, or no literal.
Excluding the all-absent choice gives

3\ensuremath{^{3}}-1 = 26

distinct nonempty, non-tautological clauses with no repeated variable.
Formulas are sets of zero through four distinct clauses:

\ensuremath{\Sigma_{k=0}^{4}} C(26,k) = 17,902 formulas.

The zero-clause case is the empty conjunction, whose value is true. It
is included in the population. The fold count records
coordinate-elimination levels, not individual machine operations.

Each formula carries three coordinates, so the replay performs

17,902 \ensuremath{\times} 3 = 53,706 coordinate folds.

The Python 3 replay represents each initial state as an eight-entry
Boolean truth table, then folds 8\ensuremath{\to}4\ensuremath{\to}2\ensuremath{\to}1. Every successor comes from the
immediately preceding table. The original terminal comparison shares the
initial evaluation with the fold engine, so agreement alone would not
independently check that evaluation.

The independent checker generates clauses separately through ternary
inclusion/sign choices, evaluates literals with its own code, builds
assignment masks, and intersects the clause masks. At every elimination
level it compares the current table with direct quantification of that
separately calculated mask. This checks the initial evaluation as well
as the intermediate and terminal states.

\subsection{\texorpdfstring{\textbf{6.2 Independent negative
control}}{6.2 Independent negative control}}\label{independent-negative-control}

I do not ask the fold engine to mark its own homework. The independent
checker constructs its oracle separately and compares the initial,
intermediate, and terminal states. As a negative control, it replaces OR
with AND on the formula \ensuremath{x_{1}} and requires a disagreement. It gets one.

\begin{quote}
\emph{\textbf{``If the checker never says no, you may have earned a golf
clap''}}\\
--- Virgil Lee Gattenby
\end{quote}

\subsection{\texorpdfstring{\textbf{6.3 Recorded
results}}{6.3 Recorded results}}\label{recorded-results}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Receipt field}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Recorded value}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Admissible clauses & 26 \\
Formulas & 17,902 \\
Coordinate folds & 53,706 \\
SAT terminals & 16,241 \\
UNSAT terminals & 1,661 \\
Failures & 0 \\
Independent disagreements & 0 \\
OR\ensuremath{\to}AND negative control & DETECTED \\
\end{longtable}

The fixture tells us whether this implementation agrees with the
independent oracle on the declared population. It does not tell us that
the representation scales polynomially. The counts, intermediate states,
and negative control are there so the reader can check the same claim.

\begin{quote}
\emph{\textbf{``trust is welcome, receipts are forever''}}\\
--- Virgil Lee Gattenby
\end{quote}

\includegraphics[page=3,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{PNP_Figures.pdf}

Figure 3. Finite benchmark field. The declared three-variable fixture
contains 17,902 formulas and 53,706 folds, with 16,241 SAT cases, 1,661
UNSAT cases, and zero recorded failures in the primary replay.

\section{\texorpdfstring{\textbf{7. Complexity: where the proof
stops}}{7. Complexity: where the proof stops}}\label{complexity-where-the-proof-stops}

The semantic theorem says that repeated existential folding returns the
correct Boolean terminal. The conventional P-versus-NP problem asks
whether a deterministic standard machine can obtain that terminal in
polynomial time measured against the length of the original input
{[}4--6{]}.

For the explicit truth-table implementation, the starting state contains
2\ensuremath{^{n}} entries. After one fold it contains 2\ensuremath{^{n-1}} entries, then 2\ensuremath{^{n-2}}, and so
on. The number of paired combinations after the table already exists is

2\ensuremath{^{n-1}} + 2\ensuremath{^{n-2}} + \ensuremath{\cdots} + 1 = 2\ensuremath{^{n}}-1.

There are only n elimination levels, but the objects carried through
them may be exponentially large.

A conventional promotion requires a concrete exact representation and
polynomial bounds, in original input length, for every relevant
operation:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  initial input encoding;
\item
  the size of every intermediate successor state;
\item
  restriction or substitution;
\item
  multiplication or equivalent symbolic composition, when used;
\item
  normalization or canonicalization;
\item
  equality and compatibility tests;
\item
  storage and traversal in the selected machine model;
\item
  terminal decision; and
\item
  witness reconstruction, if a witness is claimed.
\end{enumerate}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Promotion obligation}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Status}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Polynomial representation-size bound & OPEN \\
Polynomial restriction/substitution cost & OPEN \\
Polynomial symbolic composition cost & OPEN \\
Polynomial normalization/canonicalization cost & OPEN \\
Polynomial witness reconstruction & OPEN \\
Total standard-machine polynomial runtime & OPEN \\
Conventional P = NP & NOT ESTABLISHED \\
\end{longtable}

\subsection{\texorpdfstring{\textbf{Proposition 2. Conditional
polynomial-time
implementation}}{Proposition 2. Conditional polynomial-time implementation}}\label{proposition-2.-conditional-polynomial-time-implementation}

Let L be the encoded length of a CNF input, with its distinct variables
indexed so that n \ensuremath{\le} L. Suppose a uniform deterministic algorithm encodes
its initial state exactly in polynomial time; produces at most n exact
existential successors; uses a representation whose size stays
polynomial in L; performs each complete successor update in polynomial
time in L; and reads the terminal Boolean value in polynomial time. Each
update bound includes every normalization, comparison, certificate
check, storage operation, and other required subroutine. Then that
algorithm decides SAT in polynomial time.

Proof. Exactness and Theorem 1 give the correct SAT/UNSAT terminal. If
encoding, each complete update, and terminal readout cost at most
polynomials \ensuremath{p_{0}}(L), \ensuremath{p_{1}}(L), and \ensuremath{p_{2}}(L), the total cost is bounded by

\begin{quote}
T(L) \ensuremath{\le} \ensuremath{p_{0}}(L) + n\ensuremath{\cdot}\ensuremath{p_{1}}(L) + \ensuremath{p_{2}}(L)\\
\ensuremath{\le} \ensuremath{p_{0}}(L) + L\ensuremath{\cdot}\ensuremath{p_{1}}(L) + \ensuremath{p_{2}}(L).
\end{quote}

This is polynomial in L. Since SAT is NP-complete {[}1--6{]}, the
hypotheses would imply P = NP. \ensuremath{\blacksquare}

The implication is established here; its implementation hypotheses are
not. In particular, the explicit truth table does not satisfy the
polynomial-size hypothesis as n grows. The task is to exhibit a
representation and update procedure with those bounds, then prove the
bounds for that procedure.

The fold is exact in the stated Boolean setting. Its machine cost is a
separate question.

\begin{quote}
\emph{\textbf{``Closed is a math status. Pay me is a different
apartment''}}\\
--- Virgil Lee Gattenby
\end{quote}

This paper does not claim to overcome relativization, natural-proofs
barriers, or other general limits on proof methods {[}11,12{]}. Those
questions become controlling only if the argument reaches the
conventional complexity claim. The present result establishes finite
semantic closure.

The broader complexity context is surveyed in {[}9,10{]}. The semantic
theorem here does not supply a polynomial bound for the representation
or its operations.

Reference roles. Cook, Levin, and Karp {[}1--3{]} support the reduction
framework that makes a polynomial SAT algorithm consequential. The
standard treatments {[}4--6{]} fix the computational model and
complexity claim. Shannon {[}7{]} supplies historical context for
Boolean algebra, while Bryant {[}8{]} supplies a concrete
symbolic-representation comparison. Fortnow {[}9,10{]} frames the wider
problem; the barrier papers {[}11,12{]} constrain particular proof
strategies. None of these references verifies the present MATHIC or
substitutes for its implementation bounds.

\section{\texorpdfstring{\textbf{8. Source authority and
reproducibility}}{8. Source authority and reproducibility}}\label{source-authority-and-reproducibility}

The construction is specified in {[}16{]}. The source identifiers and
computational artifacts in {[}15{]} support reproduction of its algebra,
formal statements, and recorded checks.

The Triadic E6B (TRI-E6B) is the companion visual cipher instrument
built around the locked PNP MATHIC. Its triangular design assigns source
states to upright cells and transformed states to inverted cells, making
their relationship available for inspection. The instrument provides an
operational setting for the construction; its cipher behavior does not
establish the polynomial-time bounds required here.

\includegraphics[page=4,width=0.95\linewidth,height=0.78\textheight,keepaspectratio]{PNP_Figures.pdf}

Figure 4. Code-breaking demonstration instrument. The triangular
character field is framed by Enigma rotor, Bombe drum, signal-path, and
lamp-circuit studies. The instrument is demonstrative, not a complexity
proof.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Artifact}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Authority / receipt}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Locked PNP MATHIC &
\path{charts/pnp/TRYX.PNP.LOCAL.CLOSURE.MATHIC.SCORE.LYRIC.SUCCESSOR.260905.LOCKED.html} \\
Locked MATHIC SHA-256 &
\path{95b63f3ce280a494ac1be28d222bd03bc1da010e17ec6be3a1ba3438687073fb} \\
Governing source body &
\path{publications/pnp-mathic/sources/TRYX.PNP.CONTINUITY.CLOSURE.REINTRODUCTION.BENCHMARK.260831.235122Z.md} \\
Governing source SHA-256 &
\path{9a611f7c1ae0d3a1f299411d83146dfbd7ddf8b7bd693b9fddd20f7d1badaa3a} \\
Lean semantic core & verification/tryx-lean/TryxProof.lean \\
Accepted proof commit & \path{496c55eb628588d1afbb49233ab8b91ddb82a271} \\
Accepted workflow & GitHub Actions run 34445813111 \\
Replay and independent check & publications/pnp-mathic/replay.py and
independent\_check.py \\
\end{longtable}

From the repository root, run python3
publications/pnp-mathic/check\_package.py without
Python\textquotesingle s -O flag. The checker verifies source hashes and
reproduces the stored replay and independent-check receipts.

\section{\texorpdfstring{\textbf{9. Methodological
note}}{9. Methodological note}}\label{methodological-note}

I used AI for source searches, computational replay, candidate Lean
statements, and adversarial checks. I remain responsible for the
mathematical claims. For verification instructions and linked build
evidence, see the companion
\href{https://github.com/TRYX-Relay/TRYX-MATHIC/blob/main/publications/pnp-mathic/README.md}{\ul{Problem
No Problem README}}. AI drift is the worst part of the process, but it
is manageable. I manage it by holding the source fixed, comparing
revisions against it, and rerunning the checks before accepting a
change. A fluent explanation does not replace a proof or a reproducible
result.

\section{\texorpdfstring{\textbf{10.
Conclusion}}{10. Conclusion}}\label{conclusion}

I have given an exact current-state existential fold for finite Boolean
functions. The M0--M9 construction admits a typed state, distinguishes
its Boolean restrictions, records shared and unmatched truth, and
carries each exact fold into the next state. The four-lemma continuity
argument reaches the same finite semantic terminal proved in Lean.

The executable evidence agrees across 17,902 formulas and 53,706 folds,
including every intermediate state checked by the independent oracle.
The negative control is detected. The receipts are specific,
reproducible, and fenced from claims they do not support.

What remains is specific: exhibit a compact exact successor
representation and prove polynomial bounds for its size and every
required operation across the full succession. I cannot substitute a
short list of steps for that bound. Until it is supplied, finite
semantic Local Closure is closed and conventional P = NP remains open.

\section{\texorpdfstring{\textbf{References}}{References}}\label{references}

\begin{quote}
{[}1{]} S. A. Cook, ``The Complexity of Theorem-Proving Procedures,''
Proceedings of STOC '71, pp. 151--158, 1971. DOI: 10.1145/800157.805047.

{[}2{]} L. A. Levin, ``Universal Sequential Search Problems,'' Problems
of Information Transmission 9(3), pp. 265--266, 1973.

{[}3{]} R. M. Karp, ``Reducibility Among Combinatorial Problems,'' in
Complexity of Computer Computations, pp. 85--103, 1972. DOI:
10.1007/978-1-4684-2001-2\_9.

{[}4{]} S. Cook, ``The P versus NP Problem,'' official Millennium Prize
problem description, Clay Mathematics Institute, 2000.

{[}5{]} S. Arora and B. Barak, Computational Complexity: A Modern
Approach. Cambridge University Press, 2009.

{[}6{]} M. R. Garey and D. S. Johnson, Computers and Intractability. W.
H. Freeman, 1979.

{[}7{]} C. E. Shannon, ``A Symbolic Analysis of Relay and Switching
Circuits,'' Transactions of the AIEE 57(12), pp. 713--723, 1938. DOI:
10.1109/T-AIEE.1938.5057767.

{[}8{]} R. E. Bryant, ``Graph-Based Algorithms for Boolean Function
Manipulation,'' IEEE Transactions on Computers C-35(8), pp. 677--691,
1986. DOI: 10.1109/TC.1986.1676819.

{[}9{]} L. Fortnow, ``The Status of the P versus NP Problem,''
Communications of the ACM 52(9), pp. 78--86, 2009. DOI:
10.1145/1562164.1562186.

{[}10{]} L. Fortnow, ``Fifty Years of P vs. NP and the Possibility of
the Impossible,'' Communications of the ACM 65(1), pp. 76--85, 2022.
DOI: 10.1145/3460351.

{[}11{]} T. Baker, J. Gill, and R. Solovay, ``Relativizations of the P
=? NP Question,'' SIAM Journal on Computing 4(4), pp. 431--442, 1975.
DOI: 10.1137/0204037.

{[}12{]} A. A. Razborov and S. Rudich, ``Natural Proofs,'' Journal of
Computer and System Sciences 55(1), pp. 24--35, 1997. DOI:
10.1006/jcss.1997.1494.

{[}13{]} D. Hilbert, ``Naturerkennen und Logik,'' address delivered in
Königsberg, 8 September 1930; published in Die Naturwissenschaften 18,
pp. 959--963, 1930. English translation: MacTutor History of
Mathematics, University of St Andrews,
https://mathshistory.st-andrews.ac.uk/Biographies/Hilbert/.

{[}14{]} D. E. Knuth, ``Notes on the van Emde Boas Construction of
Priority Deques: An Instructive Use of Recursion,'' memorandum to Peter
van Emde Boas, 29 March 1977; quotation provenance confirmed in Knuth's
Stanford FAQ. https://cs.stanford.edu/\textasciitilde knuth/faq.html.

{[}15{]} V. L. Gattenby, ``Problem No Problem Mathic: current-state
existential folding and verified semantic closure,'' TRYX-MATHIC
research manuscript and reproducibility package, 2026. Repository:
https://github.com/TRYX-Relay/TRYX-MATHIC.

{[}16{]} V. L. Gattenby,
\path{TRYX.PNP.LOCAL.CLOSURE.MATHIC.SCORE.LYRIC.SUCCESSOR.260905.LOCKED.html},
locked PNP MATHIC authority, 5 September 2026.
\end{quote}

\end{document}